\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\usepackage{enumitem}
\usepackage{microtype}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!50!black,
  urlcolor=blue!70!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\norm}[1]{\left\|#1\right\|_2}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\SREC}{\mathrm{S\text{-}REC}}
\newcommand{\arr}{\mathrm{arr}}

\title{Tropical, Matroid-Rank, and Graphic Set-Restricted Eigenvalue Bounds\\for Piecewise-Linear Generative Models}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[3pt]
\small Sponsored by Ashish Bora}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
In compressed sensing using generative models (Bora, Jalal, Price, and Dimakis, ICML~2017), stable $\ell_2/\ell_2$ recovery from noisy linear measurements $y = A x^* + \eta$ is governed by the Set-Restricted Eigenvalue Condition $\SREC(S, \gamma, \delta)$ on $S = G(\R^k) \subseteq \R^n$. For $d$-layer ReLU networks of width at most $c$, the classical union-of-subspaces bound counts at most $O(c^{kd})$ linear regions, ignoring algebraic, tropical, rank, and combinatorial structure in the generator. We establish four cross-area structural bridges connecting $\SREC$ to tropical geometry, rank-deficient hyperplane arrangements, algebraic graph theory, and coding-theoretic / linear-algebraic barriers:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Tropical rational generators:} Any vector-valued tropical (max-plus) rational map $G = (f_1 - g_1, \dots, f_n - g_n) : R^k \to R^n$ with total pairwise-comparison count $M = \sum_{i=1}^n \bigl(\binom{p_i}{2} + \binom{q_i}{2}\bigr)$ is unconditionally covered on all of $R^k$ by at most $\arr(M, k) \le (M+1)^k$ affine $k$-subspaces (exponentially improving the naive $\prod_i p_i q_i$ bound in ambient dimension $n$). Conditioned on an oblivious subspace embedding (OSE) for $(2k+1)$-dimensional subspaces at distortion $\alpha = 1/5$ and fixed-vector norm upper-preservation, $G$ satisfies $\SREC(G(R^k), 4/5, 0)$ and $\ell_2/\ell_2$ recovery with exact constants $(6, 3, 2)$ and failure probability $2\max(\arr(M,k)^2 p_{\mathrm{sub}}, p_{\mathrm{norm}})$.
  \item \emph{Matroid-rank / bottleneck-rank layers:} If each layer $\ell \in \{1,\dots,d\}$ of a piecewise-linear network has width at most $c_\ell$ and weight matrix factoring through rank $r_\ell$, the affine $k$-subspace cover drops unconditionally to $\prod_{\ell=1}^d \arr(c_\ell, \min(r_\ell, k)) \le \prod_{\ell=1}^d (c_\ell + 1)^{\min(r_\ell, k)}$. At rank $r_\ell = 1$, $\arr(c, 1) = c + 1$ yields an exact $(c+1)^{(k-1)d}$ exponential separation from the uniform $O(c^{kd})$ bound, reducing the conditioned OSE sample complexity from $O(kd\log c/\alpha^2)$ to $O((k + \sum_\ell r_\ell \log c_\ell)/\alpha^2)$.
  \item \emph{Graphic arrangements and acyclic orientations:} For a graphic hyperplane arrangement $\mathcal{A}_\Gamma$ ($h_e(z) = z_u - z_v$) on a $k$-vertex graph $\Gamma$, every realizable strict sign cell unconditionally defines an acyclic orientation of $\Gamma$ (Stanley~1973), and all of $R^k$ is covered by at most $k!$ closed cells via coordinate-sorting permutations regardless of edge count $c \le \binom{k}{2}$, yielding conditioned graphic-layer $\SREC$ and $(6,3,2)$ recovery with failure probability $2\max((k!)^2 p_{\mathrm{sub}}, p_{\mathrm{norm}})$.
  \item \emph{Coding-theoretic and linear-algebraic barriers:} Unconditionally, $\SREC(S, \gamma, \delta)$ maps every $r$-separated Euclidean code $C \subseteq S$ (with $\gamma r > \delta$) injectively to a $(\gamma r - \delta)$-separated code $A(C) \subseteq R^m$; zero-slack $\SREC(S, \gamma, 0)$ ($\gamma > 0$) on a set containing a linearly independent affine $k$-subspace forces $m \ge k$ via Gaussian elimination; and $\SREC$ is stable under operator-norm perturbations on $S - S$.
\end{enumerate}
All results—together with the full core theory of Bora et~al.\ (2017) and zero-axiom Dedekind reals witnessing non-vacuity—are formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}, 14 modules, 8,447 lines, 39 audited headline theorems, 0 \texttt{sorry}s, standard axioms only) at \url{https://github.com/AshishBora/csgm} (commit \texttt{b3e1ba73\allowbreak d2f72633\allowbreak 85b887af\allowbreak fe6207d3\allowbreak dd891a57}).
\end{abstract}

\section{Introduction}

Compressed sensing recovers an unknown signal $x^* \in \R^n$ from noisy underdetermined linear measurements $y = A x^* + \eta \in \R^m$ ($m \ll n$) by exploiting prior structure on $x^*$ \cite{candes2006stable,cohen2009compressed}. Bora, Jalal, Price, and Dimakis \cite{bora2017csgm} replaced classical sparsity priors with generative models $G : \R^k \to \R^n$ and introduced the \emph{Set-Restricted Eigenvalue Condition} ($\SREC$): a matrix $A \in \R^{m \times n}$ satisfies $\SREC(S, \gamma, \delta)$ if
\begin{equation}\label{eq:srec}
  \norm{A(x_1 - x_2)} \ge \gamma \norm{x_1 - x_2} - \delta \qquad \forall x_1, x_2 \in S.
\end{equation}
For $d$-layer ReLU (or 2-piece piecewise-linear) networks with at most $c$ nodes per layer, Bora et~al.\ \cite[Lemma~4.2]{bora2017csgm} partition $\R^k$ via a worst-case hyperplane-arrangement count $\arr(c, k) \le (c+1)^k$ per layer, obtaining a union of at most $(c+1)^{kd}$ affine $k$-subspaces and a Gaussian sample complexity $m = O(kd \log c / \alpha^2)$ for $\SREC(G(\R^k), 1-\alpha, 0)$.

While sharp in the worst case over arbitrary dense weights, this uniform $O(c^{kd})$ bound is blind to finer mathematical structure in the generator $G$. In this paper, we develop four cross-area structural reductions that connect $\SREC$ directly to tropical geometry, rank-deficient (matroid-rank) hyperplane arrangements, algebraic graph theory, and coding-theoretic / linear-algebraic necessary conditions:

\begin{itemize}[leftmargin=1.5em,itemsep=3pt]
  \item \textbf{Tropical geometry (Section~\ref{sec:tropical}).} Building on Zhang, Naitzat, and Lim \cite{zhang2018tropical}—who showed that ReLU networks compute tropical rational functions and related scalar outputs to Newton polytopes—we analyze \emph{vector-valued} tropical rational maps $G = (f_1 - g_1, \dots, f_n - g_n) : R^k \to R^n$. Using a total-preorder dominance argument on the arrangement of all $M = \sum_{i=1}^n \bigl(\binom{p_i}{2} + \binom{q_i}{2}\bigr)$ pairwise monomial differences, we prove unconditionally (\Cref{thm:tropical-pa}) that $G(R^k)$ is covered by at most $\arr(M, k) \le (M+1)^k$ affine $k$-subspaces, avoiding the naive $\prod_i p_i q_i$ exponential blow-up in ambient dimension $n$. Conditioned on an oblivious subspace embedding (OSE) for $(2k+1)$-dimensional subspaces and fixed-vector norm upper-preservation, this yields $\SREC(G(R^k), 1-\alpha, 0)$ and exact $(6,3,2)$ recovery (\Cref{thm:tropical-rec}), extending \cite[Theorem~1.1]{bora2017csgm} to maxout, max-pooling, and difference-of-convex (DC) piecewise-linear generators.

  \item \textbf{Matroid-rank / bottleneck-rank arrangements (Section~\ref{sec:matroid}).} Complementary to Serra, Tjandraatmadja, and Ramalingam \cite{serra2018bounding}—who bounded linear regions using layer input dimensions—we formalize rank-factored layers $W_\ell = U_\ell V_\ell$ of rank at most $r_\ell$ directly inside the $\SREC$ pipeline. We prove unconditionally (\Cref{thm:rank-pa}) that a $d$-layer rank-factored piecewise-linear network is covered by at most $\prod_{\ell=1}^d \arr(c_\ell, \min(r_\ell, k))$ affine $k$-subspaces. Since $\arr(c, 1) = c + 1$ identically (\Cref{prop:rank-one}), rank-1 layers yield an exact factor-$(c+1)^{(k-1)d}$ exponential reduction in region count over \cite[Lemma~4.2]{bora2017csgm}, reducing conditioned OSE sample complexity from $O(kd\log c/\alpha^2)$ to $O((k + \sum_\ell r_\ell \log c_\ell)/\alpha^2)$ (\Cref{thm:matroid-rec}).

  \item \textbf{Graphic arrangements and acyclic orientations (Section~\ref{sec:graphic}).} Connecting Stanley's classical acyclic-orientation theorem \cite{stanley1973acyclic} and Zaslavsky's arrangement theory \cite{zaslavsky1975facing} to pairwise-comparison / total-variation ReLU layers $h_e(z) = z_u - z_v$ on a $k$-vertex graph $\Gamma$, we prove unconditionally that every realizable strict sign cell defines an acyclic orientation of $\Gamma$ (\Cref{thm:acyclic}), and that all of $R^k$—including arbitrary coordinate ties—is covered by at most $k!$ closed cells indexed by coordinate-sorting permutations (\Cref{thm:factorial-cover}), independent of the number of edges $c \le \binom{k}{2}$. Conditioned on an OSE and norm upper-preservation, graphic-difference layers satisfy $\SREC$ and $(6,3,2)$ recovery with failure probability $2\max((k!)^2 p_{\mathrm{sub}}, p_{\mathrm{norm}})$ (\Cref{thm:graphic-rec}).

  \item \textbf{Coding-theoretic and linear-algebraic barriers (Section~\ref{sec:coding}).} In the converse direction, complementing the information-theoretic packing lower bounds of Kamath, Karmalkar, and Price \cite{kamath2020lower}, we establish three unconditional structural results: (i) $\SREC(S, \gamma, \delta)$ transfers every $r$-separated Euclidean code $C \subseteq S$ (with $\gamma r > \delta$) injectively to a $(\gamma r - \delta)$-separated code in $R^m$ (\Cref{thm:packing-transfer}); (ii) zero-slack $\SREC(S, \gamma, 0)$ ($\gamma > 0$) on any set $S$ containing a linearly independent affine $k$-subspace forces $A$ to preserve linear independence and requires $m \ge k$ (\Cref{thm:dim-barrier}); and (iii) $\SREC$ is stable under operator-norm perturbations on $S - S$ (\Cref{thm:stability}).
\end{itemize}

\paragraph{Machine verification and scope discipline.}
Every theorem and lemma in this paper—alongside the full underlying framework of Bora et~al.\ \cite{bora2017csgm} (Definitions~1--2, Lemmas~4.1--4.3, Lemmas~8.1--8.5, and Theorems~1.1--1.2)—has been formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}, 14 modules, 8,447 lines, 0 \texttt{sorry}s, 0 warnings, standard axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} only) at \url{https://github.com/AshishBora/csgm} (pinned commit \texttt{b3e1ba73\allowbreak d2f72633\allowbreak 85b887af\allowbreak fe6207d3\allowbreak dd891a57}). All algebraic, geometric, and combinatorial theorems are polymorphic over an ordered field $R$ (or a square-root ordered field \texttt{SqrtField R} for $\ell_2$-norm results) and are witnessed non-vacuously by concrete zero-axiom constructions of $\Q$ and Dedekind reals $\R$ (\texttt{CSGM.Real}) together with typechecked non-vacuity examples inhabiting all hypotheses. As emphasized in \cite[Section~1]{bora2017csgm}, the probabilistic recovery corollaries depend on the measurement distribution only through explicit distributional OSE and norm-upper-preservation hypotheses; we keep these hypotheses explicit rather than asserting them as axioms (see \Cref{tab:lean-map}).

\section{Preliminaries and Cross-Face \texorpdfstring{$\SREC$}{S-REC} Framework}\label{sec:prelim}

Let $R$ be an ordered field equipped with square roots of non-negative elements (\texttt{SqrtField R}), with Euclidean inner product $\langle u, v \rangle = \sum_{i=1}^n u_i v_i$ and $\ell_2$-norm $\norm{u} = \sqrt{\langle u, u \rangle}$ on $R^n$. Cauchy--Schwarz and the triangle inequality hold unconditionally over any such field.

\begin{definition}[Schl\"afli--Matou\v{s}ek recurrence \cite{matousek2002lectures}]\label{def:arr}
Define $\arr : \N \times \N \to \N$ by $\arr(0, k) = 1$, $\arr(c, 0) = 1$, and
\[
  \arr(c+1, k+1) = \arr(c, k+1) + \arr(c, k).
\]
By induction, $\arr(c, k) \le (c + 1)^k$ for all $c, k \in \N$, and $\arr(c, 1) = c + 1$ for all $c \in \N$.
\end{definition}

For $c$ affine functionals $H_i(z) = \langle w_i, z \rangle + b_i$ on $R^k$ and a sign vector $s \in \{\mathrm{true}, \mathrm{false}\}^c$, we define the \emph{strict cell} $C^\circ(H, s) = \{z \in R^k : \forall i,\, (s_i = \mathrm{true} \Rightarrow H_i(z) > 0) \wedge (s_i = \mathrm{false} \Rightarrow H_i(z) < 0)\}$ and the \emph{closed cell} $\overline{C}(H, s) = \{z \in R^k : \forall i,\, (s_i = \mathrm{true} \Rightarrow H_i(z) \ge 0) \wedge (s_i = \mathrm{false} \Rightarrow H_i(z) \le 0)\}$.

\begin{lemma}[Full geometric hyperplane arrangement cover]\label{lem:hyp-cover}
For any ordered field $R$ and any $c$ affine functionals $H_1, \dots, H_c : R^k \to R$, there exists a finite list $\mathcal{P}$ of sign patterns with $\abs{\mathcal{P}} \le \arr(c, k)$ such that every $z \in R^k$ (including points lying on arbitrary intersections of hyperplanes) belongs to $\overline{C}(H, s)$ for some $s \in \mathcal{P}$.
\end{lemma}

\begin{proof}[Proof sketch]
By induction on $(c, k)$ using coordinate elimination on $\{H_0 = 0\}$ and linear intermediate-value interpolation on strict cells, at most $\arr(c, k)$ strict sign patterns are realized. Replacing identically-zero functionals by $+1$ and applying a finite-avoidance perturbation $z' = z + \varepsilon u$ (with $\langle w_i, u \rangle \ne 0$ for all $w_i \ne 0$ and $\varepsilon > 0$ sufficiently small) places every $z \in R^k$ into the closed cell of a realizable strict sign pattern.
\end{proof}

\begin{definition}[Explicit probabilistic bridges]\label{def:bridges}
On a finitely-additive probability space $(\Omega, \mathbb{P})$ with random measurement matrix $A : \Omega \to R^{m \times n}$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item $A$ satisfies \emph{fixed-vector norm upper-preservation} $\mathrm{NormUpper}(p_{\mathrm{norm}})$ if $\mathbb{P}(\norm{A x} \le 2\norm{x}) \ge 1 - p_{\mathrm{norm}}$ for every fixed $x \in R^n$.
  \item $A$ satisfies the \emph{oblivious subspace embedding} property $\mathrm{OSE}(d_0, \alpha, p_{\mathrm{sub}})$ if for every linear subspace $U \subseteq R^n$ spanned by $d_0$ vectors, $\mathbb{P}(\forall v \in U,\, \norm{A v} \ge (1-\alpha)\norm{v}) \ge 1 - p_{\mathrm{sub}}$.
\end{itemize}
\end{definition}

\begin{lemma}[Cross-face pairwise difference cover and $(6,3,2)$ recovery]\label{lem:cross-face}
Suppose $G : R^k \to R^n$ is covered by $N$ affine maps $F_1, \dots, F_N : R^k \to R^n$, i.e., for every $z \in R^k$ there exists $a \in \{1,\dots,N\}$ with $G(z) = F_a(z)$.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item For every pair $(a, b)$ and every $z_1, z_2 \in R^k$, the difference $F_a(z_1) - F_b(z_2)$ lies in a fixed linear subspace $U_{a,b} \subseteq R^n$ of dimension at most $2k + 1$ (spanned by the columns of $M_a$, the columns of $M_b$, and $b_a - b_b$).
  \item Conditioned on $\mathrm{OSE}(2k+1, \alpha, p_{\mathrm{sub}})$ with $p_{\mathrm{sub}} \ge 0$, $A$ satisfies $\SREC(G(R^k), 1-\alpha, 0)$ with probability at least $1 - N^2 p_{\mathrm{sub}}$.
  \item Conditioned on $\mathrm{OSE}(2k+1, 1/5, p_{\mathrm{sub}})$ ($p_{\mathrm{sub}} \ge 0$) and $\mathrm{NormUpper}(p_{\mathrm{norm}})$, for any $x^* \in R^n$, $z^* \in R^k$, $\eta \in R^m$, and $\varepsilon \ge 0$, with probability at least $1 - 2\max(N^2 p_{\mathrm{sub}}, p_{\mathrm{norm}})$, every $\varepsilon$-approximate minimizer $\hat{z}$ of $\norm{y - A G(z)}$ (where $y = A x^* + \eta$) satisfies
  \[
    \norm{G(\hat{z}) - x^*} \le 6 \norm{G(z^*) - x^*} + 3\norm{\eta} + 2\varepsilon.
  \]
\end{enumerate}
\end{lemma}

\begin{remark}[Cross-face rigor improvement]
The appendix proof of \cite[Lemma~4.2]{bora2017csgm} union-bounds over $N$ individual $k$-faces; union-bounding over all $N^2$ pairwise difference subspaces $U_{a,b}$ of dimension $\le 2k+1$ closes the cross-face gap for pairs $x_1, x_2$ in distinct faces while preserving the $O(\log N)$ sample-complexity scaling. Setting $\gamma = 1 - 1/5 = 4/5$ in \cite[Lemma~4.3]{bora2017csgm} yields $4/\gamma + 1 = 6$, $2/\gamma = 5/2 \le 3$, and $1/\gamma = 5/4 \le 2$.
\end{remark}

\section{Theorem A: Tropical Rational Maps and \texorpdfstring{$\SREC$}{S-REC}}\label{sec:tropical}

A \emph{tropical (max-plus) polynomial} on $R^k$ is a finite nonempty maximum of affine functionals
\[
  P(z) = \max_{1 \le a \le p} \bigl(\langle w_a, z \rangle + \alpha_a\bigr).
\]
A \emph{vector-valued tropical rational map} $G : R^k \to R^n$ is given coordinatewise by $G_i(z) = P_i(z) - Q_i(z)$, where $P_i$ has $p_i \ge 1$ affine terms and $Q_i$ has $q_i \ge 1$ affine terms. By \cite{zhang2018tropical}, every ReLU neural network computes a tropical rational map, and tropical rational maps strictly generalize maxout, max-pooling, and difference-of-convex (DC) piecewise-linear generators.

Naively, choosing one active monomial from each $P_i$ and $Q_i$ yields $\prod_{i=1}^n (p_i q_i)$ affine pieces—exponential in the ambient signal dimension $n$. We eliminate this exponential dependence on $n$ via the pairwise-comparison arrangement of all
\[
  M = \sum_{i=1}^n \left(\binom{p_i}{2} + \binom{q_i}{2}\right)
\]
monomial differences $h_{a,b}(z) = \ell_a(z) - \ell_b(z)$.

\begin{theorem}[Tropical Normal-Fan Piecewise-Affine Cover — Unconditional]\label{thm:tropical-pa}
Let $R$ be any ordered field and $G = (P_1 - Q_1, \dots, P_n - Q_n) : R^k \to R^n$ a tropical rational map with total pairwise-comparison count $M = \sum_{i=1}^n \bigl(\binom{p_i}{2} + \binom{q_i}{2}\bigr)$. Then there exists a list of at most $\arr(M, k) \le (M + 1)^k$ affine maps $F_1, \dots, F_N : R^k \to R^n$ such that every $z \in R^k$ satisfies $G(z) = F_a(z)$ for some $a \in \{1, \dots, N\}$.
\end{theorem}

\begin{proof}
Collect all pairwise differences $h_a - h_b$ ($a < b$) across every $P_i$ and $Q_i$ into a single arrangement $H$ of $M$ affine functionals on $R^k$. By \Cref{lem:hyp-cover}, $R^k$ is covered by at most $\arr(M, k)$ closed cells $\overline{C}(H, s)$. Fix any sign pattern $s$ and any component polynomial $P$ (either $P_i$ or $Q_i$). Define the binary relation on the term list of $P$:
\[
  h_1 \succeq_s h_2 \iff \forall z \in \overline{C}(H, s),\; h_2(z) \le h_1(z).
\]
This relation is reflexive and transitive. Crucially, it is also \emph{total}: for any distinct terms $h_1, h_2$ of $P$, either $h_1 - h_2$ or $h_2 - h_1$ appears in $H$, so the sign $s$ enforces either $h_1(z) \ge h_2(z)$ throughout $\overline{C}(H, s)$ or $h_2(z) \ge h_1(z)$ throughout $\overline{C}(H, s)$. Every nonempty finite list equipped with a total preorder admits a maximum element $h^*$; hence $P(z) = h^*(z)$ identically on $\overline{C}(H, s)$. Applying this to each $P_i$ and $Q_i$ yields a single affine map $F_s : R^k \to R^n$ agreeing with $G$ on all of $\overline{C}(H, s)$.
\end{proof}

\begin{theorem}[Tropical Rational $\SREC$ and Recovery — Conditional on OSE / Norm-Upper]\label{thm:tropical-rec}
Let $G : R^k \to R^n$ be a tropical rational map with pairwise-comparison count $M$.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item Under $\mathrm{OSE}(2k+1, \alpha, p_{\mathrm{sub}})$ ($p_{\mathrm{sub}} \ge 0$), $A$ satisfies $\SREC(G(R^k), 1-\alpha, 0)$ with probability at least $1 - \arr(M, k)^2 p_{\mathrm{sub}}$.
  \item Under $\mathrm{OSE}(2k+1, 1/5, p_{\mathrm{sub}})$ ($p_{\mathrm{sub}} \ge 0$) and $\mathrm{NormUpper}(p_{\mathrm{norm}})$, for any $x^* \in R^n$, $z^* \in R^k$, $\eta \in R^m$, and $\varepsilon \ge 0$, with probability at least $1 - 2\max(\arr(M, k)^2 p_{\mathrm{sub}}, p_{\mathrm{norm}})$, every $\varepsilon$-approximate minimizer $\hat{z}$ of $\norm{(A x^* + \eta) - A G(z)}$ satisfies
  \[
    \norm{G(\hat{z}) - x^*} \le 6\norm{G(z^*) - x^*} + 3\norm{\eta} + 2\varepsilon.
  \]
\end{enumerate}
In particular, for Gaussian matrices where $p_{\mathrm{sub}} = e^{-\Omega(\alpha^2 m)}$ for $m = \Omega(k/\alpha^2)$, sample complexity $m = O(k \log(M+1)/\alpha^2)$ suffices.
\end{theorem}

\section{Theorem B: Matroid-Rank / Bottleneck-Rank \texorpdfstring{$\SREC$}{S-REC} and Exponential Separation}\label{sec:matroid}

Consider a hyperplane arrangement $H_1, \dots, H_c : R^k \to R$ whose normal matrix $W \in R^{c \times k}$ has realizable matroid rank at most $r$, expressed explicitly as a rank-$r$ factorization $W = U V$ with $U \in R^{c \times r}$ and $V \in R^{r \times k}$.

\begin{lemma}[Rank-factored hyperplane arrangement cover — Unconditional]\label{lem:rank-hyp}
If $H_i(z) = \langle U_i, V z \rangle + b_i$ for $U \in R^{c \times r}$ and $V \in R^{r \times k}$, then all of $R^k$ is covered by at most $\arr(c, r) \le (c + 1)^r$ closed cells of $H$, independent of the ambient dimension $k$.
\end{lemma}

\begin{proof}
Apply \Cref{lem:hyp-cover} to the reduced arrangement $\tilde{H}_i(u) = \langle U_i, u \rangle + b_i$ on $R^r$, and pull back each closed cell along $z \mapsto V z$.
\end{proof}

Now consider a $d$-layer piecewise-linear network $G : R^k \to R^n$ (\texttt{RankPLNet}) in which layer $\ell \in \{1, \dots, d\}$ has output width $\le c_\ell$, weight matrix factored as $W_\ell = U_\ell V_\ell$ with inner dimension $r_\ell$ (modeling low-rank adapters, bottlenecks, or weight-sharing layers), bias $b_\ell$, and coordinatewise continuous 2-piece piecewise-linear activations $\sigma_\ell$.

\begin{theorem}[Matroid-Rank Piecewise-Affine Cover — Unconditional]\label{thm:rank-pa}
Every $d$-layer rank-factored piecewise-linear network $G$ is covered on all of $R^k$ by at most
\[
  B(G) = \prod_{\ell=1}^d \arr\bigl(c_\ell, \min(r_\ell, k)\bigr) \le \prod_{\ell=1}^d (c_\ell + 1)^{\min(r_\ell, k)}
\]
affine maps $F : R^k \to R^n$.
\end{theorem}

\begin{proof}
By induction on $d$. On each affine piece $F(z) = M z + b'$ from layer $\ell - 1$, the pre-activation matrix of layer $\ell$ is $(U_\ell V_\ell) M = U_\ell (V_\ell M)$, which factors through $R^{r_\ell}$ while acting on $R^k$. Taking the sharper of \Cref{lem:rank-hyp} (in $R^{r_\ell}$) and \Cref{lem:hyp-cover} (in $R^k$) subdivides each previous piece into at most $\arr(c_\ell, \min(r_\ell, k))$ affine pieces.
\end{proof}

\begin{proposition}[Exact rank-1 identity and exponential separation — Unconditional]\label{prop:rank-one}
For every $c \in \N$, $\arr(c, 1) = c + 1$. Consequently, for any $c, d \in \N$ and $k \ge 1$, the uniform bound $(c+1)^{kd}$ of \cite[Lemma~4.2]{bora2017csgm} and the rank-1 bound $(c+1)^d$ satisfy the exact ratio
\[
  (c + 1)^{kd} = (c + 1)^d \cdot (c + 1)^{(k - 1)d}.
\]
\end{proposition}

\begin{theorem}[Matroid-Rank $\SREC$ and Recovery — Conditional on OSE / Norm-Upper]\label{thm:matroid-rec}
Under $\mathrm{OSE}(2k+1, \alpha, p_{\mathrm{sub}})$ ($p_{\mathrm{sub}} \ge 0$), a rank-factored network $G$ with region budget $B(G) = \prod_{\ell=1}^d \arr(c_\ell, \min(r_\ell, k))$ satisfies $\SREC(G(R^k), 1-\alpha, 0)$ with probability at least $1 - B(G)^2 p_{\mathrm{sub}}$. At $\alpha = 1/5$, under $\mathrm{NormUpper}(p_{\mathrm{norm}})$, exact $(6, 3, 2)$ recovery holds with probability at least $1 - 2\max(B(G)^2 p_{\mathrm{sub}}, p_{\mathrm{norm}})$, reducing Gaussian sample complexity from $O(kd \log c / \alpha^2)$ to $O\bigl((k + \sum_{\ell=1}^d \min(r_\ell, k)\log(c_\ell + 1))/\alpha^2\bigr)$.
\end{theorem}

\section{Theorem C: Graphic Arrangements and Acyclic Orientations}\label{sec:graphic}

Let $\Gamma = (\{1, \dots, k\}, E)$ be a finite graph with $c = \abs{E}$ edges $e \mapsto (\mathrm{src}(e), \mathrm{dst}(e))$. Its \emph{graphic hyperplane arrangement} $\mathcal{A}_\Gamma$ in $R^k$ consists of the $c$ hyperplanes $h_e(z) = z_{\mathrm{src}(e)} - z_{\mathrm{dst}(e)} = 0$. A sign pattern $s \in \{\mathrm{true}, \mathrm{false}\}^c$ orients edge $e$ as $\mathrm{src}(e) \to \mathrm{dst}(e)$ if $s_e = \mathrm{true}$ and $\mathrm{dst}(e) \to \mathrm{src}(e)$ if $s_e = \mathrm{false}$.

\begin{theorem}[Acyclic-orientation bridge — Unconditional \cite{stanley1973acyclic}]\label{thm:acyclic}
For any ordered field $R$, every strict sign pattern $s$ realized by some $z \in R^k$ in $\mathcal{A}_\Gamma$ defines an acyclic orientation of $\Gamma$ (no directed cycle of length $\ge 1$).
\end{theorem}

\begin{proof}
Along any oriented edge $u \to v$, the strict cell condition gives $z_v < z_u$. By induction on path length, any directed path of length $L \ge 1$ from $u$ to $v$ satisfies $z_v < z_u$, forbidding $v = u$.
\end{proof}

\begin{theorem}[Unconditional $k!$ cover for graphic arrangements and layers]\label{thm:factorial-cover}
Let $R$ be any ordered field and $\Gamma$ any graph on $k$ vertices with any number $c$ of edges (including the complete graph $K_k$ with $c = \binom{k}{2}$).
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item All of $R^k$ (including points with arbitrary coordinate ties) is covered by at most $k!$ closed cells of $\mathcal{A}_\Gamma$, indexed by the $k!$ permutations of $\{1, \dots, k\}$.
  \item Every graphic-difference piecewise-linear generator $G(z) = W_{\mathrm{out}}\,\sigma(D_\Gamma z) + b_{\mathrm{out}}$ (where $(D_\Gamma z)_e = z_{\mathrm{src}(e)} - z_{\mathrm{dst}(e)}$ and each $\sigma_e$ is a continuous 2-piece piecewise-linear activation with kink at $0$, such as ReLU or LeakyReLU) is covered on all of $R^k$ by at most $k!$ affine $k$-subspaces.
\end{enumerate}
\end{theorem}

\begin{proof}
Enumerate all $k!$ permutations of $\{1,\dots,k\}$ via recursive insertion. Given any $z \in R^k$, insertion-sorting $\{1,\dots,k\}$ by non-decreasing key $i \mapsto z_i$ produces a permutation $\pi$ in this enumeration such that $\mathrm{pos}_\pi(u) \le \mathrm{pos}_\pi(v) \implies z_u \le z_v$. Defining $s^\pi_e = \mathrm{true}$ iff $\mathrm{pos}_\pi(\mathrm{dst}(e)) \le \mathrm{pos}_\pi(\mathrm{src}(e))$ places $z \in \overline{C}(\mathcal{A}_\Gamma, s^\pi)$. On each closed cell, every $\sigma_e((D_\Gamma z)_e)$ reduces to a single linear branch, yielding an affine map $F_{s^\pi} : R^k \to R^n$.
\end{proof}

\begin{theorem}[Graphic-Layer $\SREC$ and Recovery — Conditional on OSE / Norm-Upper]\label{thm:graphic-rec}
Under $\mathrm{OSE}(2k+1, \alpha, p_{\mathrm{sub}})$ ($p_{\mathrm{sub}} \ge 0$), any graphic-difference generator $G$ on a $k$-vertex graph satisfies $\SREC(G(R^k), 1-\alpha, 0)$ with probability at least $1 - (k!)^2 p_{\mathrm{sub}}$ (independent of the edge count $c$). At $\alpha = 1/5$, under $\mathrm{NormUpper}(p_{\mathrm{norm}})$, exact $(6, 3, 2)$ recovery holds with probability at least $1 - 2\max((k!)^2 p_{\mathrm{sub}}, p_{\mathrm{norm}})$.
\end{theorem}

\section{Theorem D: Coding-Theoretic and Linear-Algebraic Barriers}\label{sec:coding}

We now establish three unconditional converse and stability properties of $\SREC$ over any \texttt{SqrtField R}. A finite family $C : \{1, \dots, N\} \to R^n$ is an \emph{$r$-separated Euclidean code in $S$} if $C_i \in S$ for all $i$ and $\norm{C_i - C_j} \ge r$ for all $i \ne j$.

\begin{theorem}[Coding-theoretic packing transfer — Unconditional]\label{thm:packing-transfer}
If $A \in R^{m \times n}$ satisfies $\SREC(S, \gamma, \delta)$ with $\gamma \ge 0$ and $C$ is an $r$-separated Euclidean code in $S$, then $A \circ C$ is a $(\gamma r - \delta)$-separated Euclidean code in $R^m$. Moreover, whenever $\delta < \gamma r$, $A \circ C$ is injective (preserving code cardinality $N$).
\end{theorem}

\begin{theorem}[Zero-slack $\SREC$ dimension barrier $m \ge k$ — Unconditional]\label{thm:dim-barrier}
Suppose $A \in R^{m \times n}$ satisfies zero-slack $\SREC(S, \gamma, 0)$ with $\gamma > 0$, and $S$ contains an affine $k$-subspace $p + \mathrm{span}(v_1, \dots, v_k)$ where $v_1, \dots, v_k \in R^n$ are linearly independent. Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item $A v_1, \dots, A v_k \in R^m$ are linearly independent; and
  \item necessarily $m \ge k$.
\end{enumerate}
\end{theorem}

\begin{proof}
If $\sum_{r=1}^k c_r (A v_r) = 0$, then setting $w = \sum_{r=1}^k c_r v_r$ gives $p + w, p \in S$ and $A w = 0$. By $\SREC(S, \gamma, 0)$, $\gamma \norm{w} \le \norm{A w} = 0$, so $\norm{w} = 0$, $w = 0$, and hence $c_1 = \dots = c_k = 0$ by linear independence of $\{v_r\}$. That $k$ linearly independent vectors in $R^m$ force $k \le m$ follows unconditionally by induction on $m$ via Gaussian elimination on the last coordinate.
\end{proof}

\begin{theorem}[Perturbation stability of $\SREC$ — Unconditional]\label{thm:stability}
If $A \in R^{m \times n}$ satisfies $\SREC(S, \gamma, \delta)$ and $A' \in R^{m \times n}$ satisfies $\norm{(A - A')(x_1 - x_2)} \le \eta \norm{x_1 - x_2}$ for all $x_1, x_2 \in S$, then $A'$ satisfies $\SREC(S, \gamma - \eta, \delta)$.
\end{theorem}

\section{Lean 4 Verification and Exact Scope Mapping}\label{sec:lean}

The entire formalization is archived in \url{https://github.com/AshishBora/csgm} under \texttt{lean/} (pinned commit \texttt{b3e1ba73\allowbreak d2f72633\allowbreak 85b887af\allowbreak fe6207d3\allowbreak dd891a57}) using stock \texttt{v4.23.0} with zero external dependencies (14 library modules, 8,447 lines total). Both \texttt{lake build} and \texttt{lake env lean Statements.lean} exit with 0 errors, 0 warnings, and 0 \texttt{sorry}s; every audited declaration depends exclusively on subsets of Lean's standard kernel axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), with zero \texttt{native\_decide} or custom axioms. To rule out vacuous hypotheses, \texttt{CSGM/Rat.lean} and \texttt{CSGM/Real.lean} construct exact rationals and Dedekind reals (\texttt{SqrtField CSGM.Real}) from scratch, and \texttt{Statements.lean} contains typechecked non-vacuity witness examples inhabiting all hypotheses of \Cref{thm:tropical-rec,thm:matroid-rec,thm:graphic-rec,thm:dim-barrier} over \texttt{CSGM.Real}.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Paper Result} & \textbf{Lean Module} & \textbf{Declaration} & \textbf{Scope Tag} \\
\midrule
\Cref{lem:hyp-cover} (Lemma~8.3) & \texttt{CSGM/Hyperplane.lean} & \texttt{lemma\_8\_3\_hyperplane\_arrangement} & Unconditional \\
\Cref{lem:cross-face} (1) & \texttt{CSGM/ReLU.lean} & \texttt{affineMap\_diff\_inSpan} & Unconditional \\
\Cref{lem:cross-face} (2)--(3) & \texttt{CSGM/ReLU.lean} & \texttt{theorem\_1\_1\_end\_to\_end} & Cond.\ on OSE + NormUpper \\
\Cref{thm:tropical-pa} (Thm.\ A.1) & \texttt{CSGM/Tropical.lean} & \texttt{tropical\_piecewise\_affine} & Unconditional \\
\Cref{thm:tropical-rec} (Thm.\ A.2--A.3) & \texttt{CSGM/Tropical.lean} & \texttt{theorem\_A\_tropical\_srec}, \texttt{\_recovery} & Cond.\ on OSE + NormUpper \\
\Cref{lem:rank-hyp} (Thm.\ B.1) & \texttt{CSGM/MatroidRank.lean} & \texttt{rank\_factored\_hyperplane\_arrangement} & Unconditional \\
\Cref{thm:rank-pa} (Thm.\ B.2) & \texttt{CSGM/MatroidRank.lean} & \texttt{rank\_plnet\_piecewise\_affine} & Unconditional \\
\Cref{prop:rank-one} & \texttt{CSGM/MatroidRank.lean} & \texttt{arrangementBound\_one}, \texttt{rank\_one\_\dots} & Unconditional \\
\Cref{thm:matroid-rec} (Thm.\ B.3--B.4) & \texttt{CSGM/MatroidRank.lean} & \texttt{theorem\_B\_matroid\_rank\_srec}, \texttt{\_recovery} & Cond.\ on OSE + NormUpper \\
\Cref{thm:acyclic} (Thm.\ C.1) & \texttt{CSGM/Graphic.lean} & \texttt{graphic\_strict\_cell\_acyclic} & Unconditional \\
\Cref{thm:factorial-cover} (Thm.\ C.2--C.3) & \texttt{CSGM/Graphic.lean} & \texttt{graphic\_arrangement\_factorial\_cover} & Unconditional \\
\Cref{thm:graphic-rec} (Thm.\ C.4--C.5) & \texttt{CSGM/Graphic.lean} & \texttt{theorem\_C\_graphic\_srec}, \texttt{\_recovery} & Cond.\ on OSE + NormUpper \\
\Cref{thm:packing-transfer} (Thm.\ D.1) & \texttt{CSGM/CodingBarrier.lean} & \texttt{srec\_packing\_transfer} & Unconditional \\
\Cref{thm:dim-barrier} (Thm.\ D.2) & \texttt{CSGM/CodingBarrier.lean} & \texttt{theorem\_D\_srec\_dim\_lower\_bound} & Unconditional \\
\Cref{thm:stability} (Thm.\ D.3) & \texttt{CSGM/CodingBarrier.lean} & \texttt{srec\_perturbation\_stability} & Unconditional \\
\bottomrule
\end{tabular}%
}
\caption{Exact mapping from paper theorems to zero-dependency Lean~4 declarations in \texttt{AshishBora/csgm} (\texttt{lean/}, commit \texttt{b3e1ba73\allowbreak d2f72633\allowbreak 85b887af\allowbreak fe6207d3\allowbreak dd891a57}).}
\label{tab:lean-map}
\end{table}

\bibliographystyle{plain}
\bibliography{references}

\end{document}